\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[final,hidelinks]{hyperref}
\usepackage[expansion=false]{microtype}
\hypersetup{
 pdftitle={Hidden symmetries and restrictions in monotone decision tree learning},
 pdfauthor={Nazeeh Abdul-Hadi},
 pdfsubject={Proper learning under the uniform distribution},
 pdfkeywords={Monotone functions, partial symmetry, membership queries, decision trees}}
\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\{0,1\}}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ee}{\mathbb E}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Prb}{\mathbb P}
\newcommand{\Class}{\mathcal C}
\newcommand{\Rep}{\mathcal R}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title[Hidden symmetries and restrictions]{Hidden symmetries and restrictions\\in monotone decision tree learning}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}

\begin{abstract}
We give a deterministic exact learner for increasing Boolean functions
with hidden groups of interchangeable bits. Under the promise of an
ordinary tree with $s$ leaves, it runs in polynomial time if each
group has at least logarithmic size and every threshold used in that
group stays a fixed fraction away from the endpoints. The rule
combining group counts is unrestricted. We bound both the search and
the fully expanded tree by a sum over sets of groups, using a comparison
that permits arbitrary interleaving of the bits.

On the same learnable class we show a limitation of describing the
remaining function by overwriting bits in a few sets. Even if each
set can be any clique of the interaction graph, no fixed number
suffices for small weighted discrepancy at all accuracies. We
allow complete changes of the positions and values and polynomial
growth in tree size. A six-variable calculation, a composition
argument and an estimate for stopped paths give the separation.
The general monotone learning question remains open.
\end{abstract}
\maketitle

\section{Introduction}

A learner has membership access to an increasing function
$f\colon\bits^n\to\bits$. An ordinary decision tree makes
single-coordinate tests and gives a Boolean label at each leaf.
The learner is told that some such tree for $f$ has at most $s$
leaves. Every occurrence counts, including copies made when a
subproblem has several uses. Can it return a tree of uniform error
at most $\eps$ in time polynomial in $n,s,1/\eps$, with probability
at least $2/3$? Growth in size and a nonmonotone hypothesis are
allowed. This is the monotone-target milestone of Blanc, Lange,
Qiao and Tan~\cite[Section~4]{problem}.

For a simple example, replace each input of an arbitrary increasing
function by the majority of a fresh group of $m$ bits. There are
$N$ groups, $m$ is odd, and the learner is told neither the grouping
nor the function on the $N$ inputs. When $m$ is at least a positive
constant times $\log(2N)$, we obtain exact polynomial-time learning.
The number of groups can be much larger than $\log s$. The reason
is that a tree reaching a decision about a group must pay for many
possible answer strings. We show how this observation can be used
when the groups are still only partially distinguished and even
when their thresholds depend on other inputs.

There is another reason to study this example. A proposed way
of constructing a small tree is to store restrictions of $f$,
then use them to describe the functions needed at later nodes.
We construct examples of exactly the above form on which a
large collection of possible descriptions fails. We make no
assumption about how that collection was found. Its restriction
is on the sets of coordinates that can be used together.
The upper bound succeeds by organizing the computation by
group counts.

\subsection{An exact learner}

Two coordinates are interchangeable if their transposition
preserves $f$. This is an equivalence relation, by conjugation
of transpositions. Use any partition $\Class$ of the relevant
coordinates into groups of interchangeable coordinates. The
maximal such groups give one choice. A coordinate is relevant
if flipping it can change the function. Throughout, logs are binary.

For $C\in\Class$, write $m_C=|C|$. When we fix all other
coordinates, the remaining function is constant or a threshold
on the number of ones in $C$. Let $T_C\subseteq\{1,\ldots,m_C\}$
be the nonempty set of thresholds used, with threshold $t$
meaning acceptance at $t$ or more ones. Define
\begin{align}
 a_C&=\min T_C-1,\qquad b_C=m_C-\max T_C,\nonumber\\
 W_C&=\binom{a_C+b_C}{a_C},\qquad
 Q_C=1+\sum_{t\in T_C}\binom{m_C+1}{t},\label{eq:weights}\\
 A(\Class,s)&=\sum_{\substack{J\subseteq\Class\\
                       \prod_{C\in J} W_C\le s}}
                       \ \prod_{C\in J} Q_C .\label{eq:sum}
\end{align}
Empty products are one. We call $W_C$ the reserve. It counts
ways to see $a_C$ ones and $b_C$ zeros while every possible
threshold outcome is still attainable. The role of $Q_C$ is
to pay for writing a scan of a group as a binary tree.

\begin{theorem}\label{th:learn}
Given $n,s$ and membership queries, a deterministic algorithm
writes an exact ordinary tree with at most $A(\Class,s)$ leaves
in time $\poly(n,s,A(\Class,s))$. The same algorithm has this
guarantee for every partition above. It needs no partition,
thresholds or additional parameters.
\end{theorem}

The number of leaves of \emph{each failed proposal} satisfies
the same bound. The running time counts these proposals, the
search for them and every actual copy of every subtree.

\begin{corollary}\label{co:main}
For every real $p\ge0$,
\begin{equation}\label{eq:gen}
 A(\Class,s)\le s^p\prod_{C\in\Class}
                         (1+Q_C/W_C^p).
\end{equation}
In particular, each of the following hypotheses gives polynomial
time for fixed positive constants $\eta,\delta$.
\begin{enumerate}
\item There are $N$ groups. Each has size at least
$\eta\log(2N)$ and all thresholds of a group of size $m$
lie in $[\delta m,(1-\delta)m]$.
\item There are $N$ groups. Each has size at least
$N^\eta$ and uses only threshold two.
\end{enumerate}
One may also include additional groups for which the sum of
$\log Q_C$ is $O(\log(2ns))$, in particular logarithmically
many unrestricted individual bits.
\end{corollary}

\begin{proof}
In each summand of~\eqref{eq:sum} insert the factor
$(s/\prod_{C\in J} W_C)^p\ge1$ and include the other summands
in the product expansion. For the first assertion about learning,
$a_C,b_C\ge\fl{\delta m/2}$ once $m\ge 2/\delta$.
Thus $\log W_C=\Omega_\delta(m)$ by the central binomial
coefficient bound, while $Q_C\le 1+2^{m+1}$. Take $p$ large
enough that $Q_C/W_C^p\le1/N$ for all sufficiently large $N$.
For bounded $N$ the ratios remain bounded by constants depending
on $\eta,\delta$ and $p$. For threshold two,
$W_C=m-1$ and $Q_C=1+\binom{m+1}{2}$. Here take $p>2+1/\eta$.
Extra groups contribute at most $\prod_C(1+Q_C)$ over those
groups, polynomial by the stated condition and $Q_C\ge2$.
\end{proof}

For an odd majority with $m=2u+1$ the reserve is
$\binom{2u}{u}$ and $Q_C\le 5W_C$. If $u/\log(2N)$ tends to
infinity, taking $p=1+\log(5N)/\log W_C$ in~\eqref{eq:gen}
bounds the leaf count by $\exp(1)s^{1+o(1)}$ for equal group sizes.
Our results count bit operations, with the usual additional cost
of reading numerical inputs. The exact algorithm never needs
an accuracy parameter.

\subsection{An obstruction on the learnable class}

For a partial assignment $\pi$, also called a set of pins, write
$f_\pi$ for the function on the original cube that overwrites
those bits before evaluating $f$. Write
$\dist(f,g)=\Prb[f(X)\ne g(X)]$ for uniform $X$.
Two positions interact if some fixing of the other coordinates
leaves AND or OR of those positions. Use these edges to form
the interaction graph $I(f)$. For an integer $k\ge0$, let
\[
 \Rep_k(f)=\{f_\rho:\operatorname{dom}\rho
         \text{ is covered by at most }k\text{ cliques of }I(f)\}.
\]
The empty assignment is allowed. For comparison with predictors
we put $\overline\Rep_k(f)=\Rep_k(f)\cup\{0,1\}$, adjoining the
two constants. Use $\dist(g,\mathcal A)=\min_{a\in\mathcal A}
\dist(g,a)$. The assignment $\rho$ may ignore the actual
history, change values and use previously unqueried bits.

The interest of cliques is that they include the following sets.
\begin{itemize}
\item The coordinates of a minimal certificate. In the increasing
case such a certificate has a single sign. Leave two bits of
the certificate free and set every outside bit adverse to the
sign. Minimality gives AND or OR.
\item Any subset of a term with nonzero coefficient in the real
multilinear polynomial of $f$. Each mixed derivative on a pair
in the term is nonzero as a polynomial and hence at some Boolean
vertex. This gives an interaction by monotonicity.
\item Any set $S$ that every exact decision tree has to read
together on at least one path. For a missing edge leave its two
ends until last. At most one then needs reading. This also shows
that a set forced in this sense on any face with $S$ free is a
clique of the original graph.
\end{itemize}
Thus a choice of faces made using previous membership answers
cannot bring sets outside the graph into the last category.

We also consider the following search objective. A plan is a finite
binary tree with a designated function $g_v$ at each node. At an
internal root designate $f$, at other internal nodes use members of
$\overline\Rep_k(f)$, and at leaves designate their constant
labels. At an internal node $v$ test a position $i_v$. Define its
total cost, including an initial discrepancy at root $o$, by
\begin{equation}\label{eq:cost}
 \dist(f,g_o)+\sum_{v\ {\rm internal}}\sum_{b=0}^1
  2^{-\operatorname{depth}(vb)}
            \dist((g_v)_{i_v=b},g_{vb}),
\end{equation}
where $vb$ is the corresponding child. Repetition of tests is
permitted. The weights always halve on descent. The comparison
is on the whole cube after overwriting. The first term vanishes
except for a single leaf, whose cost is its direct loss against $f$.

\begin{theorem}\label{th:bad}
For every fixed $k\ge1$ there is a sequence of increasing
functions $f$ and leaf budgets $s\to\infty$ with the following
properties. Each $f$ has an exact tree of at most $s$ leaves,
on $n\le s$ variables. It is a function of $N$ disjoint
majorities of equal odd length $J$, with
\[
      N/\log s\longrightarrow\infty,\qquad
      J/\log N\longrightarrow\infty.
\]
There is $\xi\to0$ with $\log(1/\xi)=o(\log s)$ such that,
for any fixed $C\ge1$, eventually both assertions below hold.
\begin{enumerate}
\item Let $h$ be any ordinary tree with at most $s^C$ leaves
and $\dist(f,h)\le\xi$. There is an antichain of internal
nodes of $h$ reached with total probability at least $\xi$.
At each such node, with actual history $\pi$, both
$f_\pi$ and $h_\pi$ have distance at least $\xi$ from
$\overline\Rep_k(f)$. Moreover the probability-weighted sum
over the antichain of the smaller of the two distances is
at least $\xi$.
\item Every plan with at most $s^C$ leaf occurrences has
cost at least $\xi$ in~\eqref{eq:cost}, including the direct
loss convention for a single leaf.
\end{enumerate}
Alternatively one can take $\xi=1/\log s$ if the condition
$N/\log s\to\infty$ is dropped.
\end{theorem}

For example, ask for error $\eps=\xi^2$. Then any fixed
polynomial in $n,s,1/\eps$ is bounded by $s^C$ for some $C$.
The weighted discrepancy cannot be $O(\eps)$. Yet
Theorem~\ref{th:learn} learns these targets exactly in polynomial
time. The conclusion about \eqref{eq:cost} concerns a sufficient
condition for assembling a tree. It gives no lower bound on the
prediction quality of a plan with a large cost. And the
antichain assertion does not exclude arbitrary computations
using a table of restricted functions.

\subsection{Prior work}

Blanc, Lange, Qiao and Tan~\cite{blqt} give a learner with a
stronger constraint on the size of the returned tree and
almost-polynomial running time. For increasing targets their
algorithm can use random examples. O'Donnell and Servedio~\cite{os}
obtain polynomial time at fixed accuracy with a Fourier predictor.
Wang~\cite[Theorem~1.1 and Appendix~B]{wang} gives a conditional
obstruction for unrestricted targets. That reduction uses signed
comparisons and does not settle the increasing case.

Interchangeability and count vectors occur in studies of partial
symmetry~\cite{bwy} and simple games~\cite{games}. The recovery
of formulas with threshold gates by membership queries goes back
at least to Bshouty, Hancock, Hellerstein and Karpinski~\cite{bhhk}.
In our first result the function of the group counts is unknown
and may be arbitrary subject to monotonicity and the ordinary
leaf bound. It need not be a threshold function. Earlier work
on hidden gates~\cite[Theorem~1.1]{gates} bounds the time
in terms of the number of classes at each gate and uses a
partial-list symmetry test. Here we charge individual classes
even if their number in the given partition is large. Different
groups can also have adjacent thresholds. The key points are
the contribution of the reserve to arbitrary interleaved
comparisons and the control of the search sum when several
groups temporarily appear to be one. Related arguments with
unfinished lists and disjoint blocks appear in~\cite{cert}.
For weighted query arguments under composition see also
Dahiya and Mahajan~\cite{dm}.

Wang~\cite[Lemma~I.1]{wang} gives a general assembly method.
His Theorem~V.2 allows the pins to change and obstructs
approximation of the remaining hypothesis by restrictions to
unions of minimal certificates. His error and probability are
constant, with a growing number of certificates allowed.
The examples in~\cite{restrictions} obstruct covering actual
query histories by a bounded number of interaction cliques,
but allow replacement by a different history. The separation
in~\cite{faces} concerns a catalogue of sampling laws fixed
before seeing the target. Theorem~\ref{th:bad} allows arbitrary
cliques and changes of history at the same time, even if
every clique is available. We use vanishing error parameters
and a bound on the size of the output. These qualifications
matter when comparing the results.

\section{A search on incomplete information}\label{sec:partial}

It is useful to separate two tasks. First construct a tree
on which \emph{known} assignments are classified correctly.
Then use membership queries to check \emph{every} leaf. In
the first task one can use symmetry that may disappear when
the next example is found.

\subsection{Two lists of rows}

A $b$-row is a set of positions which, fixed to $b$, forces
the output $b$. Call all inputs satisfying this condition its
cone. Its extreme is the word with $b$ on the row and $1-b$
elsewhere. A prime is an inclusion-minimal row. Monotonicity
makes it sufficient to test a row at its extreme, and a minimal
certificate can use only the sign it forces. At a word with
output $b$ we may minimize by trying each deletion once, since
a failed deletion cannot become possible later.

There are at most $s$ primes in total. In any exact tree the
extremes of different primes reach different leaves. For
positive primes, two such extremes at the same leaf would
give a positive meet there, contradicting minimality. Use
the join for negative primes. Rows of opposite signs meet.

Handle constants by testing the two corners, including the
case $n=0$. Otherwise begin with one prime of each sign
and maintain lists $\mathcal P$ and $\mathcal N$ of distinct
global primes of signs one and zero. After any addition
ensure the following two properties.
\begin{enumerate}
\item For each row $P$ of either sign and each $i\in P$ there
is a row of the other sign meeting $P$ only in $i$. When
missing, flip $i$ at the extreme and minimize at the new label.
\item For every row and every transposition, if its image is
a global prime, include it in the same list. This takes a
test of the extreme and at most $n$ single deletions.
\end{enumerate}
Both checks are polynomial, and there can be at most $s$
successful additions in the entire computation.

Two coordinates that can be exchanged in both lists without
changing either list will be treated as interchangeable. These
transpositions may include some that do not preserve $f$.
Every true transposition within one of the groups in $\Class$
does preserve both lists, by the second check. Consequently
the mentioned positions form a union of true groups, and
the current classes on those positions, denoted by $\mathcal B$,
are unions of such groups. No prime can contain an irrelevant
position. Inside a current class we can permute positions
arbitrarily, also independently over several classes.

\begin{lemma}\label{le:observed}
Let $B\in\mathcal B$, $m=|B|$, and let $T_B$ be the set
of nonzero counts $|P\cap B|$ for $P\in\mathcal P$.
This set is nonempty. The nonzero counts for $\mathcal N$
are exactly $m+1-t$ for $t\in T_B$.
\end{lemma}
\begin{proof}
Any mentioned position occurs on both sides by the first check.
For a positive row meeting $B$ in $t$ positions, take a negative
row witnessing one of them. The rows have no common position
outside $B$. If the negative count in $B$ were at most $m-t$,
a permutation in $B$ could make the two rows disjoint. Their
actual intersection is a singleton, so the counts add to
$m+1$. Reverse the signs for the converse.
\end{proof}

For any group of interchangeable coordinates of the true
function, the nonzero counts in all positive primes are just
the thresholds used. A prime with $t$ positions in the group
gives a crossing at $t$ by fixing its exterior as in its extreme.
Conversely place $t$ ones at a crossing. Minimize globally.
None of those $t$ positions can disappear since even before
minimizing the exterior each is necessary. The same conclusion
holds for negative primes with $t$ replaced by $m+1-t$.

\subsection{What to request from a class}

Use~\eqref{eq:weights} on $\mathcal B$ with the observed
thresholds. Divide $\{0,\ldots,m\}$ at those thresholds into
consecutive intervals, starting a new interval at each $t$.
The category of a count is its interval. The union of the
cones of a positive row and all its images under the
permutations above consists of those words whose counts in
every class are at least the row counts. For the negative
side require at least the row counts of zeros.
By Lemma~\ref{le:observed} all these conditions are determined
by the categories. Unmentioned bits have no effect on them.

A logical tree requests the category of an entire class, once
at most on a path. It has to respect the two specified unions
of cones and can answer either way elsewhere. The specified
sets of category vectors are disjoint. At a partial assignment
of categories one can test if either sign has no compatible
row by scanning the lists. That is precisely when one can
stop with a constant.

\begin{lemma}\label{le:reserve}
There exists such a logical tree on which every path requests
a set $J$ with
\[
                          \prod_{B\in J} W_B\le s .
\]
\end{lemma}
\begin{proof}
Use a comparison tree for $f$ with at most $s$ leaves and
no repeated tests on a path. We describe how it can be
simulated given only category answers. Unmentioned positions
may be fixed arbitrarily. In a class with parameters $a,b$,
consider the possible answer strings for its first $a+b$
tests having exactly $a$ ones and $b$ zeros. The order in
which actual coordinates of the class are tested is immaterial.
The number of such strings starts at $W_B$. Every prefix of
a remaining string permits every category, since afterward
we can reach each count from $a$ to $m-b$, inclusive. This
range meets all the categories.

Before these $a+b$ tests are over, suppose the remaining
comparison subtree has $\ell$ leaves divided as
$\ell_0+\ell_1$, and the $u>0$ surviving strings are divided
as $u_0+u_1$ by the next bit in this class. Choose a reply
$i$ with
\[
                  u_i>0,\qquad \ell_i/\ell\le u_i/u .
\]
At least one exists by summation. If the tree asks for
another bit in the class \emph{after} these $a+b$ tests,
request its category now. The remaining reserve is then
one. Choose any completion with the requested category and
use it consistently in the simulation. This rule covers
$a=b=0$, in which case the request occurs on the first test.

At a simulated leaf, for every category vector compatible with
the requests there is a raw completion consistent with the
simulation. If the vector has a prescribed label, every
word with that vector has the prescription by permutation
closure. Thus the simulation is a separator. Choices
not requiring a request can be hardwired.

Multiply the ratios of comparison leaf counts along any
simulated path. The product is at least $1/s$. For each
requested class the corresponding reserve ratios multiply
to $1/W_B$. All partial products for unrequested classes
are at most one, and the remaining steps cannot increase
the comparison leaf count. This proves the claim even for
arbitrarily interleaved tests.
\end{proof}

\subsection{Finding and writing a candidate}

Search over partial category assignments for which the product
of reserves on assigned classes is at most $s$. Store one
answer per assignment. If not at a constant stop, try any
unused class that keeps the product within budget and require
success for every category child. Report failure at this
assignment if no choice works. This is an acyclic recurrence.
The order of previous requests does not affect the budget
or compatibility. Lemma~\ref{le:reserve} gives success at the
root. Write $A(\mathcal B,s)$ for~\eqref{eq:sum} on this
pass. There are at most $A(\mathcal B,s)$ assignments because
each group has at most $m+1\le Q_B$ categories. Transitions
per state and work to test a transition are polynomial in
$n,s$.

To implement a request, use a fixed order of the class bits.
Stop scanning as soon as the possible count interval is
inside a single category. Each internal node of this scan
is internal in at least one of the scans for the individual
thresholds, using the same order. In fact the count interval
straddles some threshold, and all earlier intervals contain
it. A scan at $t$ has $\binom{m}{t}$ positive leaves, indexed
by the positions of the first $t$ ones up to the last one
read. It has $\binom{m}{t-1}$ negative leaves by the dual
description. Counting internal nodes and adding one gives
at most $Q_B$ leaves for the category scan.

Expand the logical plan, making a new physical subtree for
every continuation of each scan, even on consecutive uses of
the same table entry in the expansion procedure. The number
of ordinary leaves is at most
\begin{equation}\label{eq:expanded}
       \max_{\text{logical paths }J}\prod_{B\in J}Q_B
                    \ \le\ A(\mathcal B,s).
\end{equation}
Indeed at a request multiply the largest bound for a
continuation by at most $Q_B$. This counts even a continuation
at a single exceptionally unlikely count. Each output path
uses at most $n$ distinct tests. The work is polynomial in the
listed parameters and the size of the expansion.

Finally check every physical leaf of label $b$ at the completion
of its path setting all other positions to $1-b$. If all
checks succeed, monotonicity proves exactness. Otherwise
minimize the counterexample at its actual label. Its prime
cannot be present, since the proposed tree separates the
known cones. Add the row and start another pass.

\section{Why temporary mergers are affordable}\label{sec:mergers}

It remains to compare the parameter computed on a pass with the
one in the theorem. Losing symmetry on disclosure of a new
row is a concern in both directions. A current class has more
positions than its constituents, but may have fewer levels at
which the output changes.

\begin{lemma}\label{le:merge}
Suppose a current class $B$ is a union of groups $C_j$ of
$\Class$. Then
\[
                 W_B\ge\prod_j W_{C_j},
         \qquad Q_B\le\prod_j Q_{C_j}.
\]
\end{lemma}
\begin{proof}
Write $m=|B|$, $m_j=|C_j|$, $a=a_B$, $b=b_B$,
$a_j=a_{C_j}$ and $b_j=b_{C_j}$. Every allocation of
$a+1$ positions among the constituents, up to their capacities,
occurs in a known positive row. This uses the entire orbit of
one such row. The smallest \emph{positive} count that can be
assigned to $C_j$ this way is
$\max(1,a+1-(m-m_j))$. It must be a true threshold in $C_j$.
Using a negative row of count $b+1$ in the same way gives
\begin{equation}\label{eq:project}
       a_j\le \max(0,a-(m-m_j)),\qquad
       b_j\le \max(0,b-(m-m_j)).
\end{equation}
In particular $\sum_j a_j\le a$. Indeed, if any summands
on the right are positive, their sum is at most $m-(m-a)$.
Likewise $\sum_j b_j\le b$. Choosing $a_j$ of $a_j+b_j$
independent positions for each $j$ and padding with
$a-\sum_j a_j$ chosen and $b-\sum_j b_j$ unchosen positions
gives the first inequality of the lemma.

For a group $U$ define $P_U$ and $N_U$ to count the
distinct nonempty subsets of $U$ that occur as projections
of positive and negative rows, respectively. Use known rows
for $B$ and all true rows for each $C_j$. Permutation
closure and Lemma~\ref{le:observed} give
\[
        P_U=\sum_{t\in T_U}\binom{|U|}{t},\quad
        N_U=\sum_{t\in T_U}\binom{|U|}{t-1},\quad
        Q_U=1+P_U+N_U .
\]
Each positive subset counted for $B$ can be recovered from
its constituent subsets. Any one of them can be empty,
but they cannot all be empty. Thus
$1+P_B\le\prod_j(1+P_{C_j})$. The same holds on the
negative side. Adding the two inequalities and subtracting
one gives
\[
  Q_B\le\prod_j(1+P_{C_j})+\prod_j(1+N_{C_j})-1
             \le\prod_j Q_{C_j}.
\]
The last product includes the mixed choices as well. A subset
occurring for both signs has been counted separately in the
two terms, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:learn}]
A set of current classes maps to the set of all their
constituents. This map is injective since the classes are
nonempty and disjoint. The first inequality of
Lemma~\ref{le:merge} makes the image of any affordable set
affordable for $\Class$. The second bounds each summand on
this pass by the corresponding true summand. Unmentioned
true groups cause no difficulty. Hence
$A(\mathcal B,s)\le A(\Class,s)$. The search and expansion of
Section~\ref{sec:partial} have this bound on every pass.
All counters and products have polynomial bit length since
$\log Q_C=O(m_C)$ and the groups are disjoint. At most $s$
failures are possible. A constant uses one leaf. This proves
the theorem.
\end{proof}

\begin{example}
A group of twelve bits with thresholds five and seven has
$a=4$, $b=5$ and reserve $126$. Even if a later row splits
it into two groups of six, selections in the observed orbits
have already constrained the two new threshold sets. In
particular each group of six can contribute just one bit
to the row of count five, and all six to the row of count
seven. Each therefore has reserve one. The earlier pass
could insist on a high reserve. The later one is free to
change its choice of tests entirely.
\end{example}

For singleton groups the reserve is one and $Q_C=3$.
In the absence of any symmetry the sum~\eqref{eq:sum}
can thus be $4^n$, irrespective of the small comparison
tree. The argument gives no general polynomial bound.

\section{Exact descriptions and interaction}\label{sec:exact}

We now turn to Theorem~\ref{th:bad}. A restriction has an
\emph{exact description on $k$ cliques} if it is a member
of $\Rep_k(f)$. We first work with exact descriptions,
without adjoining additional constants, and only at nonconstant
states. We use worst-case decision depth. The passage to
ordinary uniform error will require a separate argument.

Let $D(f)$ be the minimum depth of an exact ordinary tree.
In defining the following quantities we use only relevant
tests of the current remaining function. Irrelevant probes
can be suppressed, keeping either child, since they change
no remaining function. Write $M_k(f)$ for the minimum depth
under the condition that every nonconstant remaining function
has an exact description on $k$ cliques. Define $d_*(f)$ by
a different rule. Immediately before asking for $i$ we must
be able to describe the current function exactly using pins
only among the neighbors of $i$ in the \emph{original} graph
$I(f)$. Different stages may use unrelated descriptions.
Use infinity for infeasibility. The two rules need not agree.

The following elementary game interpretation will be used
throughout. If a depth is at least $l$, an adversary can
require $l$ questions or a violation of the rule, while
keeping both outputs attainable before the end. At a legal
question at least one child has required depth at least
$l-1$, by joining any two smaller trees. The rules depend on
the actual current function and in the second game also on
the proposed test. Thus the same argument applies at later
positions. When only one further question is required and a
live child exists, one can keep a live child. We call a
function \emph{live} if it is nonconstant. In the $M_k$ game
a live state with no description is itself a violation,
before the next question is selected.

\subsection{A gate with a local gap}

Label the six control positions $0,\ldots,5$ and encode a
set $P$ as $\sum_{i\in P}2^i$. The increasing functions $f_j$
in the next table are disjunctions of conjunctions with the
listed supports.
\[
\begin{array}{c|l|c}
 j&\text{supports}&
      \text{ones on the six low faces}\\ \hline
 0&22,25,26,28,37,38,41,42,49 &(11,11,11,10,9,9)\\
 1&17,18,20,36,40,48 &(20,20,18,19,12,14)\\
 2&7,22,25,26,28,33,38,42 &(11,12,13,13,13,11)\\
 3&7,17,18,20,33,36,40,48 &(20,21,20,22,16,16)
\end{array}
\]
Each control is relevant in each table. Directly on the
$64$ words,
\begin{equation}\label{eq:lattice}
           f_0=f_1\land f_2,\qquad f_3=f_1\lor f_2.
\end{equation}
For clarity, the truth tables, with the label at word $u$
as the bit of weight $2^u$, are in order
\[
\begin{array}{ll}
 \texttt{feeaeee0fec00000}&\texttt{fffffff0fefe0000}\\
 \texttt{feeaeeeafec08080}&\texttt{fffffffafefe8080}.
\end{array}
\]
Relevance is checked by finding two words differing only in
the given bit and having different labels. The counts in the last column are obtained
by summing over words with the indicated bit zero.

There are depth-five trees for all four tables. Here are
certificates in prefix order. Read a digit as a test with
its zero subtree followed by its one subtree. At a dash the
compatible words have a common label.
\begin{verbatim}
  0   320-4-5--10-5--45---45-01---012----
  1   45-23---0125-----
  2   102-3-4--53-4---230-5--45---045----
  3   045-23---125----451-2----
\end{verbatim}
The initial index is outside the code. To check a code,
start with all $64$ words, partition the current list by
each indicated test and check nonempty constant lists at
the stops and at most five tests on each path.
If the count for a low control in the table is odd, no
depth-five tree can begin with it. Indeed a tree of depth
at most four on the five remaining bits has an even number
of ones, since each leaf is empty or has even size.
In particular the only possible first control for $f_0$
is 3, and it is impossible for both $f_1$ and $f_2$. Notice also that the
parities in rows zero and one are opposite in every column.

\begin{lemma}\label{le:gate}
There is an increasing gate $G$ on $20$ relevant bits with
$D(G)=17$ and $d_*(G)=19$. Its interaction graph has
just one missing edge.
\end{lemma}
\begin{proof}
Use switches $x,y$ and six disjoint triples of bits. Apply
$f_{x+2y}$ to the six ANDs of triples. By~\eqref{eq:lattice}
the switches increase the output, and at fixed controls the
function is constant or one of the two switches. Thus the
switches are nonadjacent. Both are relevant.

Here is a small check of the other interactions. On the
logical bits $0,\ldots,5,x,y$, number $x,y$ as $6,7$.
In row $i$ of the following list, entry $j>i$ gives a word
with bits $i,j$ zero. Fix all the other bits as in this word.
The two singleton extensions have equal outputs, and the
empty and double extensions have different outputs.
\[
\begin{array}{c|rrrrrrr}
 i\backslash j&1&2&3&4&5&6&7\\\hline
 0&24&24&16&8&4&16&6\\
 1&&16&16&4&4&16&5\\
 2&&&16&2&1&16&3\\
 3&&&&1&1&17&33\\
 4&&&&&1&1&7\\
 5&&&&&&4&1
\end{array}
\]
Each logical interaction lifts to any corresponding physical
pair by setting the other bits in their triples high. Inside
a triple use a pivotal context for its control.
Testing both switches and using the depth-five codes costs
at most $2+3\cdot5$. For the second game ask the $18$ control
bits first and then the one remaining switch if needed.
The history before any such test uses only its neighbors.
Irrelevant tests can be suppressed.

For the lower bounds answer the first two probes into any
triple by ones. Completion of a triple is a logical control
question. This simulation produces a decision tree on the
eight logical bits. Every path with $q$ control questions
and $u$ switch questions costs at least $3q+u$ raw probes.
The simulation can be made on all logical inputs by placing
the logical control value at the last tested bit of its
triple. Any unfinished triple can be completed either way.
Up to the first completed triple all six logical controls
are still relevant for any fixed switch values.

If at most one switch has been asked at the first control
question, answer that switch zero. The possible tables include
$f_0$ and one of $f_1,f_2$. At least one has odd count on
the chosen low face. Fixing the remaining switches accordingly
requires six control questions on some path, by the parity
test above. This costs at least $18$, and at least $19$ if
one switch was asked first. In the unrestricted game, if
both switches come first, set them to zero. Table $f_0$
requires five controls since a tree of depth at most four
cannot have an odd count on any of the low faces, even by
restriction. Thus $D(G)\ge17$.

In the second game the two switches cannot both be asked
before the first logical control if the first switch was
answered zero. A description for the second test could not
pin the first switch by nonadjacency, or the second by
relevance. It could not make any triple constant either.
Put the bits of each triple on the diagonal, equal to a
common bit for that triple. Any live increasing restriction
of a triple still gives that bit. The proposed description
would give the original logical function, which depends on
the first switch, whereas the actual function ignores it.

It remains to exclude a depth-$18$ strategy beginning with
a logical control before either switch. On its low face
fix both switches. Paths with at most five control questions
contribute an even number of accepted control words, since
at least one bit is free. Paths using all six controls
cannot have tested a switch anywhere, by $3q+u\le18$.
Their contribution is therefore the same for every switch
setting. This would force equal parities in the chosen
column of the table, a contradiction.
\end{proof}

\subsection{Disjoint substitution}

Let $U=H(R_1,\ldots,R_a)$ on disjoint blocks. Take the functions
increasing with all slots and all block positions relevant.
Two positions in different blocks can interact only if
their slots interact in $H$. Within a block only its own
interactions can occur. This follows by fixing everything
but the two bits. Conversely an interaction of slots lifts to
any pair across the corresponding blocks. Place the chosen
bits in pivotal contexts in their respective blocks. For a
pair in one block use a pivotal context in $H$.

At a raw restriction $\pi$, identify all bits of each block
with a single logical variable for that block. A live
restricted block gives the identity on the diagonal, and
a constant one gives its value. Thus the diagonal of $U_\pi$
is $H$ with just the determined slots pinned.
If $U_\pi=U_\rho$, the diagonals are equal. In every slot
$i$ relevant to this common diagonal,
\begin{equation}\label{eq:equality}
              (R_i)_{\pi_i}=(R_i)_{\rho_i}
\end{equation}
on the whole block. Indeed put the other blocks on their
diagonals at a pivotal context for $i$. The map on the
$i$th output is the identity in both cases. Positions
irrelevant to the diagonal cannot matter physically, since
the other live blocks independently realize both values.

\begin{lemma}\label{le:power}
Let $G^{\circ t}$ be the full $t$-level disjoint composition
of the gate in Lemma~\ref{le:gate}. Then
\[
          D(G^{\circ t})=17^t,\qquad d_*(G^{\circ t})=19^t .
\]
\end{lemma}
\begin{proof}
The usual simulation of the two optimal trees gives both
upper bounds. To check the second, suppose a block is
currently being evaluated. Use the description that
permits its logical test. For each of its pinned slots
choose a certificate forcing the specified value inside
the corresponding block. These pins are all on neighbors
of the current raw test by the lifting of interactions.
Add the local description for that test inside the block.
This represents the actual residual, since completed blocks
have already supplied their values and the logical
description agrees as a function of \emph{all} slots.
This argument also works when the values in a description
differ from the values on the path.

For the reverse inequalities suppose an outer function
has required depth at least $p$ and each inner function
at least $q$ in the game in question. Run a local depth
adversary in each relevant live block. Until both answers
would determine the block, keep it live. If depth at
least two is still required, some live child carries the
remaining lower bound. When both children are constant
at a relevant test, the bit determines the block and either
output can be given. Count a logical question now and let
the outer adversary supply its answer. At least $q$ local
probes have been made, including that question. There is
no need to query a block that has become irrelevant.

For $d_*$ we must check that each simulated question is
permitted. At a physical test in a relevant block, a
permitting description gives one for the local test by
\eqref{eq:equality}. At the last test the diagonal of
the description also permits the logical question.
It can have made constant only slots touched by its
pins. Any such other slot is a neighbor of the current
one. The current slot is still relevant immediately
before the question and cannot be pinned. Thus $p$
distinct blocks must finish, at a cost of at least $pq$,
regardless of interleaving. Apply the two comparisons
inductively.
\end{proof}

\section{Allowing several cliques}\label{sec:several}

One difficulty with using Lemma~\ref{le:power} is that
a description on $k$ cliques need not be local to the next
test. We arrange that all $k$ cliques are needed inside a
particular live block. This forces a neighbor condition one
level up. We must also ensure a cost has already been paid
inside the block.

\begin{lemma}[Delayed choice]\label{le:delay}
Let $k\ge1$ and let $B$ be an increasing function on $N_B$
relevant bits, with $D(B)\le D_B$. Write $b=1+D_B$.
For $t\ge1$, put $L=b\,19^t$. If $M_{k-1}(B)\ge L$,
there is an increasing $F$ satisfying
\begin{equation}\label{eq:params}
 M_k(F)\ge L,\qquad D(F)\le D=2b\,17^t,\qquad
 N=20^t(b+1)(1+N_B)
\end{equation}
with $N$ relevant bits.
\end{lemma}
\begin{proof}
Use a selector $R$ with $b+1$ controls and $b+1$ disjoint
copies of $B$. With zero controls high give zero, with
one control high give the corresponding copy, and with
at least two give one. This is increasing and has depth
at most $b+1+D_B=2b$. Substitute disjoint copies of $R$
in all slots of $H=G^{\circ t}$ to get $F$. All bits are
relevant by pivotal contexts. The depth and dimension
bounds follow.

\smallskip
\noindent\emph{Local play.}
While fewer than $L$ tests have been made in total, answer
the first $b$ probes to each $R$ by zero, even probes to
its data bits. Each such probe can spoil only one of the
$b+1$ addresses. After these $b$ probes choose an address
with an untouched control and an untouched copy of $B$.
Privately set the controls to select that copy and set
the rest of the exterior consistently with the past.
Give those answers when needed. Use the $M_{k-1}$ adversary
inside the selected $B$. Probes that have no effect on
its current function can be answered arbitrarily. The
selector stays live during the initial probes and as
long as this chosen copy stays live.

Count a logical question, called a commitment, only at
the first live state of the \emph{selected copy} having
no exact description on $k-1$ cliques. This rule starts
after the initial $b$ probes. An earlier failure of such
a description for $R$ is ignored. For example, the first
zero control can already destroy a description using no
pins. Before the total budget is reached, the adversary
inside $B$ prevents its determination without this event.
Thus any uncommitted selector is still live.

At commitment the physical residual of $R$ cannot have
a description on $k-1$ cliques either. Otherwise fix
the exterior of the selected copy to the privately chosen
values, in the inputs of both functions being compared.
The actual result is the remaining $B$, still live, so
the competing function must also select that same copy.
Its local pins and the intersections of the cliques with
that copy give the forbidden description.

\smallskip
\noindent\emph{Logical play.}
After a commitment we choose a logical answer and fix any
consistent physical completion realizing it. Supply those
answers later as required. The remaining logical function
is $H$ with all commitments pinned to their chosen values.
It is the actual diagonal function further restricted by
the commitments, since uncommitted slots are live and
determined slots agree with their chosen outputs. Thus
a live logical position implies a live physical position.
At a commitment to an irrelevant slot we may give any
answer. Such a slot is ignored in the logical game.

Consider a commitment in a logically relevant slot $i$.
This is an internal position of any exact physical strategy.
Take any description of the actual physical residual on
$k$ cliques. The slot $i$ is relevant to the actual
diagonal, since it is relevant even after further
restriction. By~\eqref{eq:equality} the description
represents the local residual of $R$ in that block.
Every one of the $k$ cliques must meet the block. Hence
the description touches only $i$ and neighbors of $i$
in $H$.

We next verify that this gives an allowed description
in the $d_*$ game on $H$. Some previously committed
slots may still be physically live. First take the
diagonal of the description, pinning the slots it
makes constant. It pins only touched slots and agrees
with the actual diagonal. Now also pin the previously
committed slots which are relevant in this diagonal,
using their chosen values. Irrelevant slots need no
pins. Every additional slot was touched by the description.
Indeed at its commitment the block residual differed
from its original function, which itself has an empty
description. It had therefore lost a relevant bit, and
this bit cannot return on further restriction. If the
slot is still relevant to the diagonal,
\eqref{eq:equality} forces the description to have
changed that block as well. These arguments use equality
on the full cube, including overwritten positions.
The resulting pins describe the logical function
immediately before the question. They avoid $i$ by
relevance and use only its neighbors.

We can therefore choose the answer by the $d_*$ adversary
for $H$. If play ended with fewer than $L$ probes and
no violation, fewer than $19^t$ relevant logical questions
could have occurred. Indeed each used a different selector
and at least $b$ actual probes there. By
Lemma~\ref{le:power} the logical and hence physical position
would still be live. This is impossible for an exact leaf.
The argument also covers the point just after a probe creates
the need for a commitment, since the relevant slot then
still has both outputs.
\end{proof}

For each $k,t\ge1$ construct $F_{k,t}$ as follows. For
$k=1$ take $B$ to be AND on two bits, $N_B=D_B=2$.
It has $M_0(B)=\infty$, since a first answer one leaves
a live literal different from the original function.
For $k>1$ use $F_{k-1,40t}$ as $B$ with its stated bound
$D_B$. The induction is valid since
\[
  \frac{M_{k-1}(B)}{D_B}\ \ge\
  \frac12\left(\frac{19}{17}\right)^{40t}
             \ \ge\ 2\cdot19^t ,
\]
using $19^{40}\ge 4\cdot19\cdot17^{40}$.
Thus~\eqref{eq:params} holds with
\begin{equation}\label{eq:gap}
     \frac{L}{D}=\frac12(19/17)^t,\qquad
                     \log N=O_k(t).
\end{equation}
The second statement follows by induction using the formulas
for $N,D$ and $D_B\le N_B$.

\begin{remark}
Even one clique suffices for exact descriptions if no
bound is imposed on the size of the tree for these examples.
Here are details of that qualification. For $G$, the second
strategy in Lemma~\ref{le:gate} has a description at each
internal node whose pins together with the next test form a
clique. The same is true at the selector gate before substituting
its data functions. Read the controls, then the selected bit
if needed. The controls interact pairwise by setting the two
corresponding data bits low and the other controls low.
Each control interacts with each data position, by enabling
its own address or by making another address the unique high
control before this one is tested. This property of a strategy
is preserved by disjoint substitution. Use the upper-bound
construction of Lemma~\ref{le:power}, choosing minimal
certificates inside blocks used as pins. These certificates
are cliques and the necessary cross edges lift. AND on two
bits also has the property. This proves the assertion
inductively.
\end{remark}

\section{Stopped paths under the uniform law}\label{sec:uniform}

A long worst-case path need not have appreciable uniform mass.
Also, two distinct functions could disagree on just one very
unlikely word. We deal with the two issues separately. The
constants below are absolute and are not optimized.

Take $F$ on $N$ relevant bits with $D(F)\le D$ and
$M_k(F)\ge L\ge 4(C+1)D$, with $D\ge1$ and $C\ge1$.
Substitute disjoint majorities of length
$J=2m+1$ to obtain $f$, where $m$ is a sufficiently large
multiple of $2048$. Then
\begin{equation}\label{eq:pad}
       n=NJ,\qquad s=2^{DJ},\qquad n\le s .
\end{equation}
Indeed $N\le 2^D-1$ by counting internal nodes, and
$J\le 2^{J-1}$. A depth-$D$ tree for $F$ with the
majorities written out has depth at most $DJ$.

\subsection{A change of measure}

In an ordinary tree first suppress repeated questions on
each path, retaining the forced continuations. This cannot
increase leaf count. A surviving node corresponds to an
original node with the same input event and residual, and
incomparability is preserved. In a plan instead let every
edge have half the mass of its parent. Supply independent
fair answers at repeats and keep the first answer in the
history of actual pins. They will be used to describe
the \emph{true} residual; in particular a second question
about an overwritten bit cannot change that residual.

Each raw block receives a stream of answers in the order
of fresh queries there. Call the actual raw history $\pi$.
Mark a block at its $m$th fresh question. At that time
choose its logical value by the $M_k$ adversary, using any
answer at irrelevant logical positions. These choices
determine logical pins $\lambda$. Use a fixed deterministic
adversary. Stop the analysis at the first of the following
events:
\begin{enumerate}
\item the logical residual is live and
$F_\lambda\notin\Rep_k(F)$,
\item a leaf is reached,
\item $L$ marks have been made or depth $mL$ is reached.
\end{enumerate}
Give priority to the last cutoff and then to a leaf in
ties. The resulting frontier meets each path exactly once.
A leaf reached before the last cutoff has a live logical
residual. A path reaching the last cutoff has depth at
least $mL$.

\begin{lemma}\label{le:walk}
There is a set of stopped histories of total fair mass
at least $\alpha^L$ for an absolute $\alpha>0$, with the
properties below. Replace ones by $+1$ and zeros by $-1$,
and let $S_j$ be the partial sums in any one block.
Only observed prefixes are considered.
\begin{enumerate}
\item For $j\le m$ one has $|S_j|<2\sqrt m$.
\item After a mark let $v\in\{-1,1\}$ be its chosen sign.
Then $v S_j\ge-3\sqrt m$ for $j\ge m$, and $v S_j>0$
for $j\ge 3m/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a different random experiment up to the stopping time.
On the first $m$ probes in a block take
\[
 A=\cl{2\sqrt m},\quad
 h(z)=\cos(\pi z/(2A)),\quad \gamma=\cos(\pi/(2A)).
\]
From partial sum $z$ take the two transitions with probabilities
$h(z\pm1)/(2\gamma h(z))$. They sum to one, and the walk
stays in $|z|<A$. The likelihood ratio of a prefix of length
$j$ to the fair prefix is $h(S_j)\gamma^{-j}$, by cancellation.
Over all these parts of streams the product is at most
$\gamma^{-mL}\le\exp(O(L))$, since
$\log(1/\gamma)=O(1/m)$.

At a mark the direction is known. Take the remaining
$m+1$ fair answers conditionally on the following event.
Partition the next $m$ answers into $2048$ chunks of
$u=m/2048$ bits. In each chunk require a sum in the
prescribed direction of at least $\sqrt u/2$, with all
within-chunk partial sums of absolute value at most
$8\sqrt u$. Leave the last bit unrestricted.
For a fair chunk sum $S$, expansion gives $\ee S^2=u$
and $\ee S^4=3u^2-2u$. Cauchy--Schwarz applied on
$\{S^2\ge u/4\}$ gives probability at least $3/16$
for this event and symmetry gives $3/32$ for one
direction. The partial-sum condition fails with probability
at most $1/64$. Indeed, stopping at a first excessive
partial sum, the conditional mean square of the final sum
is at least the square at the stop. The event for the
whole suffix therefore has probability at least
$(5/64)^{2048}$. This gives the second assertion of the
lemma. No completed chunk loses ground in the prescribed
direction, the next partial chunk can lose at most
$8\sqrt u$, and the first $1024$ chunks have gained at
least $512\sqrt u$. These bounds also allow for the
last bit.

For a particular stopped history multiply conditional
answer probabilities along the path. Within a suffix
after a mark their ratio to fair probabilities is the
ratio for just the exposed prefix of the conditioned suffix.
It is at most $(64/5)^{2048}$ since the conditioning
event has at least the reciprocal probability. This holds
with arbitrary interleaving. Given the past at the mark,
the suffix is drawn afresh, and the choices of which
questions to ask on a specified path add no likelihood
factor. Auxiliary coins at repeats also contribute ratio
one. There are at most $L$ marked streams. Consequently
the total ratio at any stopped history is at most
$\exp(O(L))$. The support of the experiment has the
claimed fair mass.
\end{proof}

\subsection{From approximation to exact logical restrictions}

Fix any stopped history from Lemma~\ref{le:walk}.
All probabilities in the next two lemmas are for
\emph{fresh fair input} $X$ on the whole cube, with
the specified overwrites. They are not conditional
probabilities given the walk event. Write $U_i$ for
the majority in block $i$ after the actual pins $\pi$,
and $V_i$ for its majority using another assignment $\rho$
on the \emph{same} $X$. For a pinning $\lambda$ of logical
bits, $\lambda(z)$ denotes the logical vector obtained by
overwriting $z$.

\begin{lemma}\label{le:couple}
There are constants $p,\beta\in(0,1)$, with $\beta\le p$,
such that for every logical input $z$ and each position $i$,
\[
          \Prb[U_i=\lambda(z)_i]\ge p.
\]
For any choice of $\rho$ there is a logical pinning $\sigma$
using only blocks touched by $\rho$, such that simultaneously
for all $z$ and each $i$,
\[
 \Prb[(U_i,V_i)=(\lambda(z)_i,\sigma(z)_i)]\ge\beta .
\]
\end{lemma}
\begin{proof}
Suppose $j$ bits of a block have been read. If $j\le 3m/2$,
ask the remaining fresh bits to have signed sum between
$4\sqrt m$ and $5\sqrt m$ in the desired direction.
Either value can be requested before a mark, and thereafter
we request only its prescribed value. The bounds of
Lemma~\ref{le:walk} ensure success. This experiment has
probability bounded below by a positive constant. For
completeness, for any fixed $0<u<v$ and any number
$q\in[m/2,2m+1]$ of fair signs, the probability of
a sum in $[u\sqrt m,v\sqrt m]$ has a positive lower
bound for all large $m$. Each allowed sum of the
correct parity has probability
$2^{-q}\binom q{(q+s')/2}=\Theta_{u,v}(m^{-1/2})$
by Stirling's formula for $s'=O_{u,v}(\sqrt m)$.
There are $\Theta_{u,v}(\sqrt m)$ such sums.
If $j>3m/2$, a nonnegative sum of magnitude at most
$5\sqrt m$ in the prescribed direction suffices, with
constant probability by symmetry and the second moment.
This includes the case where all bits have been read.
These arguments give $p$.

For a marked block touched by $\rho$, choose the more
likely $V_i$ conditional on the prescribed $U_i$ and pin
this value in $\sigma$. The pair has probability at least
$p/2$. If the block is marked but untouched by $\rho$,
keep it free in $\sigma$. Indeed in the preceding
experiment the sum on the remaining positions has magnitude
at most $5\sqrt m$. The original random bits on the
$j\ge m$ positions overwritten by $\pi$ are independent
of this experiment. Have them sum to between $6\sqrt m$
and $7\sqrt m$ in either direction desired for $V_i$.
This gives both required pairs with uniformly positive
probabilities.

Finally suppose the block is unmarked. Choose a most likely
$V_i$ for each value of $U_i$. These choices can be taken
nondecreasing, since the two bits are increasing functions
of independent coordinates. In detail, their covariance
is nonnegative by induction, conditioning on the last bit.
The conditional covariances are nonnegative and the two
conditional means are nondecreasing in the last bit.
Thus $\Prb[V_i=1\mid U_i=b]$ is nondecreasing in $b$.
A nondecreasing choice on the two points is the identity
or a constant. In the latter case pin the constant in
$\sigma$. If $V_i$ is untouched by $\rho$, it is fair,
so the identity is possible and is used. Each desired
pair has probability at least $p/2$. Take a common lower
bound over these cases.
\end{proof}

\begin{lemma}\label{le:distance}
If $F_\lambda$ is live, both labels of $f_\pi$ have mass at
least $p^D$. If in addition $F_\lambda\notin\Rep_k(F)$,
then
\[
               \dist(f_\pi,\overline\Rep_k(f))
                          \ge \beta^{2D}.
\]
\end{lemma}
\begin{proof}
Use a fixed depth-$D$ comparison tree for $F$.
For a desired label take an input $\lambda(z)$ giving
it. It suffices to match the $U_i$ along the comparison
path, on at most $D$ blocks. Independence across fresh
blocks gives the first bound.

If the pins of $\rho$ are covered by $k$ cliques then so
are the pins of $\sigma$ from Lemma~\ref{le:couple},
by projection of inter-block interactions. Take a $z$
at which $F_\lambda$ differs from $F_\sigma$.
Match the pairs of the lemma on the union of the comparison
paths for $\lambda(z)$ and $\sigma(z)$. This uses at most
$2D$ blocks, regardless of $N$. On this event $f_\pi$ and
$f_\rho$ differ. Its probability is at least $\beta^{2D}$.
For constants use the first assertion.
\end{proof}

\section{Consequences for trees and plans}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{th:bad}]
We first keep the parameters in Section~\ref{sec:uniform}
and write
\[
 r=\beta^{2D},\qquad
 c=\min\{\alpha p/4,\alpha\beta^2/16\},\qquad
 \xi_0=c^L.
\]
In an ordinary tree with at most $s^C$ leaves, after repeated
tests have been pruned, the mass reaching depth $mL$ is at most
\begin{equation}\label{eq:depth}
      s^C 2^{-mL}
      \le 2^{-mL/4}\le\alpha^L/4 .
\end{equation}
Indeed $2m+1\le3m$ and $L\ge4(C+1)D$. Take $m$ sufficiently
large, independently of $N$. The same estimate applies to
plans with the stated leaf bound, using fair auxiliary answers
and counting \emph{every} plan test in depth.

For an ordinary tree of error at most $\xi_0$, use the
frontier of Section~\ref{sec:uniform}. By
Lemma~\ref{le:distance}, leaves in the support of the walk
reached before the depth cutoff have total mass at most
$\xi_0/p^D\le\alpha^L/4$. Each such leaf incurs at least
$p^D$ conditional error on its full input event. At least
$\alpha^L/2$ mass is therefore at internal frontier nodes
where $\dist(f_\pi,\overline\Rep_k(f))\ge r$.
Discard those of these nodes at which
$\dist(f_\pi,h_\pi)>r/2$. Since the nodes are incomparable,
the discarded mass is at most $2\xi_0/r\le\alpha^L/8$.
At the remaining nodes both distances to the permitted
functions are at least $r/2$ by the triangle inequality.
Their weighted minimum thus sums to at least
$\alpha^L r/8\ge\xi_0$. This gives the three claimed bounds,
also on the corresponding nodes of the original tree.

For a plan let $u_v$ be $f$ with the first answers on the
path to $v$ overwritten. For a test $i$ at $v$,
$u_{vb}=(u_v)_{i=b}$ also at repeats. Put
$\Delta_v=\dist(u_v,g_v)$. Then
\[
    \frac12\sum_b\Delta_{vb}
       \le \Delta_v+
        \frac12\sum_b\dist((g_v)_{i=b},g_{vb}).
\]
This follows by the triangle inequality and averaging
the two restricted distances between $u_v$ and $g_v$.
Since the root discrepancy is included, the total cost
in~\eqref{eq:cost} bounds the weighted sum of discrepancies
on any frontier meeting each path exactly once.
A single constant leaf uses its direct loss. Apply the
frontier above. On the specified support before the cutoff,
a leaf has discrepancy at least $p^D$ and an internal stop
has discrepancy at least $r$. By~\eqref{eq:depth} their
mass is at least $3\alpha^L/4$. This proves the cost bound.

Take $F=F_{k,t}$, and round $m=(39/34)^t$ up to the next
multiple of $2048$. With $k$ fixed and $t\to\infty$,
\eqref{eq:gap} gives $L\ge4(C+1)D$ eventually for every
fixed $C$. By~\eqref{eq:params} and~\eqref{eq:pad},
\[
 \frac{m}{\log N}\longrightarrow\infty,\qquad
 \frac{L}{\log s}=O((38/39)^t),\qquad
 \frac{N}{\log s}=\Omega((40/39)^t).
\]
Thus $\xi=\xi_0$ works and the exact learner applies to the
majority groups. The logical function depends on every group.
For the alternative take $m$ at least $2^{L^2}$, increasing
it further if needed for $m/\log N\to\infty$. Then $1/\log s$
is eventually smaller than $\xi_0$. Using this smaller
parameter as both the error bound and the discrepancy
threshold proves the last assertion.
\end{proof}

\begin{corollary}\label{co:growing}
In the first sequence of Theorem~\ref{th:bad} one can
instead allow $k=\Omega(\log\log\log s)$ cliques.
\end{corollary}
\begin{proof}
Take $k=\fl{t/64}$ for $t\ge64$. In the recurrence defining
$F_{k,t}$, the exponents of the successive gates are
$t,40t,\ldots,40^{k-1}t$. Thus $\log D=O(t40^k)$ and
$\log N=O(kt40^k)$ by~\eqref{eq:params}. To see the second
bound, each of the $k$ stages adds $O(t40^k)$ to the
logarithm of the number of bits, including its factor $b+1$.
Since $40^{1/64}<39/34$, the same $m$ still satisfies
$m/\log N\to\infty$. The other estimates of the proof are
uniform in $k$. Finally
$\log\log\log s=O(k+\log t)=O(k)$, as claimed.
\end{proof}

This gives a distinction even inside the class of
Corollary~\ref{co:main}. On the large examples the loss
comes from a restriction on the \emph{intermediate
descriptions}. The true count vectors can serve a purpose
that no such collection of restrictions serves under the
given budget.

\section{Checks and open questions}\label{sec:checks}

We describe finite checks of the constructions. All bounds
above follow from the arguments and, in
Lemma~\ref{le:gate}, the small tables and codes specified
in the text.

\subsection{The learner}

For five bits we used all $7{,}581$ increasing truth tables.
One way to generate the tables on $n+1$ bits is to take
all ordered pairs of tables on $n$ bits with the first
pointwise below the second, starting from the two constants
on zero bits. We used the minimum leaf count for $s$,
computed independently by minimizing the sum of the two
smaller prices over choices of the first test, with price one
at a constant. The algorithm received membership access only.
All $242{,}592$ predictions were correct. The largest number of
stored assignments in one pass was $51$, and at most three
passes were needed. We counted $125{,}956$ output leaves.
The work on rejected trees was included separately when
checking the number of allocated nodes.

For a larger test, use two control groups and two data groups
of five bits each. Replace each group by its majority.
No high control gives zero, exactly one gives the associated
data value, and two give one. We used a comparison bound
of $20^3$ leaves from the two control scans and at most
one data scan. The learner wrote $42{,}200$ leaves, with
the two corners at every leaf giving the same correct
answer. This illustrates the difference between the
comparison budget and the size of a fully expanded output.
An example on three interlaced four-bit groups,
with counts $u,v,w$, uses the rule
\[
    (u\ge2\land v\ge3)\ \lor\
    (u\ge3\land v\ge2)\ \lor\
    (u\ge2\land w\ge2).
\]
With one additional irrelevant input and $s=2^{12}$ the learner
gave $828$ leaves. An independent test of the inequalities
for scans and mergers used all $8{,}178$ nonempty threshold
sets through size twelve, with $81{,}858$ ordered splits
into two positive sizes. The constituent thresholds were
obtained by enumerating possible allocations for each sign.

\subsection{The obstruction}

On the four tables in Lemma~\ref{le:gate}, minimizing one
plus the maximum of the child depths over possible tests
gave first-test masks $8,55,2,53$ for depth five. They
agree with the even entries in the six low faces. Expanding
the upper certificates with the two switches and the six
triples gave a depth-$17$ tree with $1{,}078$ leaves. Of
the $2^{20}$ words it accepted $54{,}464$, also obtained
by summing $7^{6-|z|} f_j(z)$ over the four $j$ and the
$64$ logical control vectors $z$, where $|z|$ counts ones.
The seven choices are the physical words giving zero in
an AND of three. For the selector in the first stage
of Lemma~\ref{le:delay}, all $299$ possible sets of at
most three initial zero answers left an intact address.
For a five-bit majority, all $34{,}263$ ordered pairs
of overwrites with the first residual live satisfied
the conditional choice calculation in
Lemma~\ref{le:couple}.

Lean~4 checks selected steps. They include the six-bit
truth-table identities and upper certificates, the
leaf-count comparison for a trace of reserve updates,
the weighted sum inequality for disjoint group mergers,
identities for partially committed blocks and the
frontier inequality with repeated tests. The probabilistic
change of measure, the construction of the adversaries
and the end-to-end learning theorem use the written proofs.

The remaining issue for learning is to avoid a search
that is too large when there are many low-reserve
groups. In particular, one cannot simply deduce a
polynomial bound from the number of singleton groups.
For the negative result we do not know whether arbitrary
clique descriptions admit a comparable obstruction at
\emph{fixed} positive error and discrepancy. Neither
question is settled by the finite tests.

\end{document}